%% file: main.tex
\documentclass[11pt,a4paper]{article}
\input{style}
\newcommand{\running}{RIGIDITY \quad / \quad FIXED-SIGNATURE PARITY}
\hypersetup{pdftitle={Parity can change among generic frameworks in a fixed signature}}
\begin{document}
{\color{ink}\huge\bfseries Parity can change among generic frameworks in a fixed signature\par}
\byline

\textbf{Abstract.} Can the graph and the ambient metric alone predict whether a generic framework has an even or an odd number of equivalent realisations up to congruence? We answer the fixed-signature parity question of Gortler and Thurston \cite[Remark 3]{GT} in the negative. In three dimensions the same labelled graph \(K_{4,6}\) has open sets of placements with 9 and 10 classes in signature \((2,1)\), and with 11 and 8 classes in signature \((1,2)\). All prescribed edge squares are positive. The proof combines a local upper bound on the number of Gram matrices with certificates accounting for every root. Lean verifies the open-set counts and local rigidity.

\head{1\quad What changes when the data change?}
Think of four anchors and six receivers. We know each receiver's squared distance to each anchor, but none of the distances within either group. We ask how many different complete tables agree with these 24 entries.

In signature \((2,1)\) the square of a displacement is \(u^2+v^2-w^2\). In signature \((1,2)\) it is \(u^2-v^2-w^2\). We keep the metric fixed throughout each comparison. Two placements are equivalent if the 24 signed squares agree. They are congruent if all 45 pair squares agree. We count the initial class and keep the labels fixed.

\begin{thm}[Variation of parity]\label{parity}
Fix either signature \((2,1)\) or \((1,2)\), positive index first. In that fixed space there are two nonempty open sets of labelled placements of \(K_{4,6}\) with strictly positive edge squares. The respective numbers of congruence classes with the same edge squares are 9 and 10 for \((2,1)\), and 11 and 8 for \((1,2)\). Each open set contains placements with all 30 coordinates algebraically independent over \(\mathbb Q\). Every placement in each of these fibres is injective and regular.
\end{thm}

Here regular means that the differential of the 24 measurements has rank 24. Injectivity means that no two labelled vertices coincide.

\sub{Why parity matters}One might hope that even when the exact count varies, its parity is determined by the graph. The theorem rules out even that prediction. For example, an enumeration routine cannot use the odd count at one generic input as a parity check on another input of the same graph in the same metric. Both counts are stable under small changes of their respective inputs.

\sub{Research roles}Daniel Kanaan directed the research. OpenAI's ChatGPT and Codex produced the mathematical arguments, computations, formal proofs and manuscript. Sections 7 and 8 give the scope of verification and the division of work.
\newpage
\head{2\quad Two inputs, one changed entry}
Number the anchors \(0,\ldots,3\) and the receivers \(4,\ldots,9\). The rows below correspond to receivers and the columns to anchors. Start with the following lengths, including the scale factor,
\[
 \ell=10^{-4}\nominal .
\]
Replace the scaled entry \(\ell_{43}=3.9037\) by \(x\), then square every entry. This gives a table \(d\) of 24 signed squares. Denote the two resulting tables in order by \(d_A,d_B\). Each row below partitions the 38 distinct complex Gram matrices belonging to that input. Each nonreal conjugate pair contributes two to the nonreal column.
\begin{center}
\begin{tabular}{r rrrrr r}\toprule
\(x\)&\((3,0)\)&\((2,1)\)&\((1,2)\)&\((0,3)\)&Nonreal&Total\\\midrule
1.9518500000&2&9&11&0&16&38\\
3.7329131250&6&10&8&0&14&38\\\bottomrule
\end{tabular}
\end{center}

\sub{Where the numbers come from}For the starting lengths from the earlier calibration study \cite{A}, the supplementary checks give 36 positive definite Gram matrices and two of signature \((2,1)\). It provided the starting lengths. The two rows above are samples 2 and 4 of a 19-input study, indexed from one. The next page reconstructs the starting table and explains the choice of these witnesses. The proof uses only the two displayed inputs.

\sub{How to read the table}At the first input, \(2+9+11=22\) matrices are real. Of these only two are positive definite. The nine matrices with two positive directions give exactly the nine classes in the first metric. At the second input there are ten such matrices. Counting both mixed columns together gives 20 and 18, so pooling them hides the effect.

\sub{Why two examples alone would not suffice}A generic placement has 30 coordinates algebraically independent over \(\mathbb Q\). Our two rational tables cannot themselves come from such placements. The proof must let \emph{all} 24 measurements vary. We first rule out any extra solution nearby, then show that each of the 38 solutions persists with its type unchanged. Finally we return to the 30 unpinned coordinates.

\sub{Stability and measurement error}The open sets guarantee persistence in exact mathematics. Their existence gives no practical noise tolerance. In particular a ball in the six unknown Gram entries is different from an error bar on the measured lengths. We draw no conclusion about reconstruction with noisy sensors.
\newpage
\head{2.1\quad How the starting table was found}
\sub{The search problem}Changing a length to gain two real solutions can destroy two existing ones. The search therefore varied a common vector of 24 squared lengths and corrected several placements together. Daniel Kanaan chose to pursue the 32-form example F64. ChatGPT designed and ran the numerical search. The labels below refer to archived inputs. The numbers in the labels count mirror poses separately. The columns count Gram matrices, including nonreal ones.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Input & Euclidean & Signature \((2,1)\) & Nonreal\\\midrule
F64 & 32 & 2 & 4\\
C68 & 34 & 2 & 2\\
J72 & 36 & 2 & 0\\
N72 & 36 & 2 & 0\\\bottomrule
\end{tabular}
\end{center}

\sub{Turning one conjugate pair into two real proposals}Let \(Q\) return the 24 edge squares, extended bilinearly over \(\mathbb C\). If a complex placement \(A+iB\) has real data \(d\), comparison of real and imaginary parts gives
\[
  Q(A)-Q(B)=d,\qquad DQ(A)B=0.
\]
Thus for every real \(k\), both \(A+kB\) and \(A-kB\) give the same modified data \(d+(1+k^2)Q(B)\). This identity suggests two candidates. It gives no guarantee that they are incongruent or that the old solutions survive.

The search first balanced the two nonreal pairs of F64. After rounding, it recomputed the roots at C68 because an auxiliary candidate had an indefinite Gram matrix. For the remaining pair, a joint least-squares correction repeatedly updated the common data and all proposed placements, recomputing right inverses of their Jacobians. This produced J72. These are numerical steps. Starting from archived intermediate data, the saved arrays at the two successful steps were reproduced byte for byte with NumPy 2.3.5 and single-threaded OpenBLAS (Haswell). The default kernel on another run gave different results. Each table was certified separately. No continuous tracking of individual roots is assumed.

\sub{Recovering every printed digit}Further optimisation and rounding of the \emph{squares} produced K72 and L72 with denominators 5000 and 2000. Write the L72 squares as \(m_j/2000\) in row order, with \(\min m_j=5037\). The final search rounded \emph{lengths}. It tested common scales on a grid, ranking candidates by predicted changes in the placements. The successful recorded grid index was 25184, starting at zero. Put
\[
 t=10^4(1+25184/30000)=55184/3,\qquad
 n_j=\operatorname{round}\!\left(t\sqrt{m_j/5037}\right).
\]
The file \texttt{Origine/reconstruire.py} verifies all 24 strict rounding inequalities using integers. The resulting \(n_j/10^4\) are exactly the lengths in Section 2. Multiplying entry \((4,3)\) by \(1/2\) or \(153/160\) gives the two parity witnesses. The proof uses the inputs alone.
\newpage
\head{3\quad An upper bound that survives perturbation}
Translate anchor 0 to zero. Write \(A\) for the other three anchor columns, \(H=A^TA\), \(X_i\) for the receivers, \(h_i=d_{i0}\), \(b_{ij}=(h_i-d_{ij})/2\), \(z=\frac12\diag H\). In complex coordinates squared distances are bilinear, without conjugation. Whenever the anchors are independent,
\[
 (b_i+z)^TH^{-1}(b_i+z)=h_i.
\]
Every nonsingular complex symmetric \(H\) factors as \(A^TA\) over \(\C\) by diagonalization by congruence. Any two such factors differ by a complex orthogonal transformation. The receivers are fixed by \(A^TX_i=b_i+z\). This gives a bijection between invertible Gram solutions and complex classes with independent anchors.

\sub{Polynomial relations}Following the implicitization approach to calibration \cite{M}, introduce
\[
  W=[I_3\ z]^T H^{-1}[I_3\ z],\qquad y_i=(b_i^T,1)^T.
\]
The six equations \(y_i^TWy_i=h_i\) are linear in the ten upper entries of \(W\). The first \(3\times3\) block recovers \(H^{-1}\). The certificate supplies 28 homogeneous relations in those ten entries and a last homogenizing variable. They can be sought by taking linear dependencies among monomials after the following substitution, where \(C=\adj H\), \(v=\diag H\), \(D=\det H\).
\[
 (W,1)\longmapsto
 \left(\begin{bmatrix}4C&2Cv\\2v^TC&v^TCv\end{bmatrix},4D\right).
\]
The integer checker expands every supplied relation and verifies that all coefficients vanish. Homogeneity and \(D\ne0\) justify the use of these identities. The list consists of three cubics, thirteen quartics and twelve quintics. We need only vanishing, with no assertion that these polynomials generate the ideal. 

\sub{Rank certificate}Set the last variable to 1 and eliminate the first six upper entries in lexicographic order. The pivot minor is nonzero. Multiply each remaining relation of original degree \(e\) by all monomials of degree at most \(6-e\) in the four remaining variables. The matrix has 360 rows in 210 monomials. The submatrix for multipliers of degree exactly \(6-e\) and columns of degree six has size \(238\times84\).

At each of the two inputs the checker exhibits minors of sizes 172 and 84 respectively, nonzero modulo the prime \(1\,000\,000\,007\), with all required denominators invertible there. This proves lower bounds on the rational ranks. The second minor reduces all degree-six monomials to lower degrees and thus, by multiplication and induction, all higher degrees. The first leaves quotient dimension at most \(210-172=38\). On any finite subset, isolate each point by multiplying affine factors, one per other point, equal to one at the chosen point and zero at that other point. Thus evaluation is onto, and even a subset of 39 distinct common zeros is impossible. The pivot and both minors depend continuously on the data wherever the pivot is nonzero. After shrinking around each input the same bound holds for every nearby table. The encoding is injective because the four free entries recover the other six and hence \(H^{-1}\).
\newpage
\head{4\quad Accounting for every root}
\sub{Why a numerical list needs a certificate}One missing class could reverse the conclusion. We prove that 38 disjoint neighbourhoods each contain a simple root. Section 3 then excludes any further invertible root, however far away it might be.
\sub{Algebraic bound}The first check uses 28 identities and the prime \(1\,000\,000\,007\). The second uses the first eleven supplied identities, a polarized bordered determinant and the prime \(65\,537\). Both verify the supplied identities coefficientwise over the integers. The second checks the six pivot columns, then 225 rows in 210 monomials. It obtains rank 84 on the degree-six columns and 172 overall at each centre. The denominators are invertible modulo the corresponding prime. Thus these are lower bounds on rational rank. The nonvanishing minors persist by continuity after clearing denominators. This last argument gives no numerical radius.

\sub{Root isolation}The second implementation expands and differentiates
\[
 -\det\begin{pmatrix}H&q_i\\q_i^T&4h_i\end{pmatrix},
 \qquad q_i=2b_i+\diag H .
\]
This is \(4\det H\) times the rational Gram residual. Use \(|a+ib|_1=|a|+|b|\), the vector maximum norm and the induced row-sum bound. Let \(r=2^{-100}\) be the radius in \emph{Gram coordinates} at fixed data, \(c\) a proposed centre, \(J\) the Jacobian and \(B\ge1\) a bound on the arguments in the ball. Here \(F_i=q_i^T\operatorname{adj}(H)q_i-4h_i\det H\). Each of the nine adjugate entries has at most two terms, each component of \(q_i\) at most three, and the determinant at most six. Thus the sum of absolute coefficients is bounded by \(9\cdot2\cdot3^2+4\cdot6=186\). Each second derivative is bounded by \(12\cdot186B^2\). The program verifies the inverse by multiplication and checks
\[
 \|J(c)^{-1}F(c)\|<r/4,\qquad
 \|J(c)^{-1}\|\,36\cdot12\cdot186 B^2r<1/2 .
\]
These bounds give a contraction into the ball and nonsingularity throughout. The balls are disjoint. Leading minor variations are bounded by \(108 B^2r\). Signs of successive pivot ratios give the inertia of each real root. The reality test uses conjugation and uniqueness or a separated imaginary coordinate.

\sub{Why these tests work}Write \(F\) for the six polynomials above. The map \(T(y)=y-J(c)^{-1}F(y)\) moves the centre by less than \(r/4\). Its derivative has norm below \(1/2\) on the ball, since each of the six entries in a Jacobian row varies along six coordinates. It therefore maps the closed ball into itself and has a unique fixed point there. The same derivative bound makes \(DF\) invertible there. This is distinct from the test \(\det H\ne0\) that allows us to use Gram coordinates.

\sub{What the two checks share}Both computations use the same proposed centres and share eleven relations. They check the two profiles in Section 2 using different expansions and different primes for the rank tests.
\newpage
\head{5\quad From roots to generic placements}
\sub{Why every competitor is covered}Write \(M_{ij}=d_{ij}-d_{i0}-d_{5j}+d_{50}\) for \(i=6,7,8\), \(j=1,2,3\). Its determinant at both inputs is
\[
 -676938235320844103832244/10^{24}.
\]
For translated receivers put the rows \((X_i-X_5)^T\) into \(U\).
\begin{proof}[Proof of Theorem~\ref{parity}]
With a fixed diagonal sign matrix \(S\), let \(A\) have the three translated anchor columns. The matrix \(M=-2USA\) has the same nonzero determinant at both centres, since it omits the moving bar. Nonvanishing persists on open neighbourhoods in \(\R^{24}\). Thus every realization, including any potential additional one, has independent anchors. Positivity of all squares and distinctness of the six first-column entries persist too. Together with anchor independence they exclude all vertex collisions.

For a real symmetric solution \(H\) of the given inertia, Sylvester's law gives \(H=A^TSA\) with \(A\) real invertible. The six receivers are uniquely determined by
\[
            A^TSX_i=b_i+\tfrac12\diag H.
\]
The Gram equations recover the remaining squares. Conversely every placement yields such a root. For another factor \(A'\), the map \(A'A^{-1}\) preserves \(S\) and carries every receiver to its counterpart. All pairwise squares determine \(H\) by polarization. Congruence and strong congruence agree here by full affine span. We quotient by all isometries without relabelling.

The 38 distinct simple roots persist on a common neighbourhood by the implicit function theorem. A real root stays real by uniqueness and conjugation. A nonreal root retains a nonzero imaginary component. Inertia is locally constant since the determinants stay nonzero. Shrink the neighbourhood to preserve the pivot and the two nonzero rank minors from Section 3. The bound of 38 then excludes additional invertible Gram solutions, even ones with singular Jacobian. A branch arriving from infinity would also violate this bound if it contributed an extra affine class there. This does not claim that a projective closure has no points at infinity.

For fixed data an infinitesimal flex satisfies \(\delta H=0\) by simplicity. After translation, \(\delta A A^{-1}\) is \(S\)-skew. Subtracting this infinitesimal isometry leaves \(\delta A=0\) and then \(\delta X_i=0\) by the displayed equations. The kernel thus consists of three translations and three infinitesimal rotations in the given metric. These are independent because the anchors span affinely. The measurement rank is \(30-6=24\).

For each fixed \(S\), pull the two neighbourhoods back by the squared measurement map on \(\R^{30}\) before pinning. Both inverse images are open and nonempty by their positive column counts. Each contains points outside the countable union of zero sets of nonzero rational polynomials. This gives the two generic placements of opposite parity in the same signature.
\end{proof}

\newpage
\head{6\quad Which question does this settle?}
Gortler and Thurston \cite{GT} ask whether the parity of the number of equivalent realizations is generic in pseudo-Euclidean spaces of dimension at least three. The question already appears on page 5 of arXiv v1 (30 December 2012, Remark 6.1). The chapter appeared in 2014. Our reference to Remark 3 is to Section 6 of arXiv v4 (posted 27 August 2017, manuscript dated 29 August). We use their Definitions 3, 4, 6 and 8. The index \(s\) in their convention is the number of negative directions.

\sub{The quotient in the question}Definition 3 of \cite{GT} restricts the signed squares on edges. Definition 4 compares all vertex pairs. We count the quotient of the first fibre by the second relation, including the initial class as in the one-class case of Remark 2. Removing that class everywhere would reverse both parities, leaving the discrepancy intact. Definition 8 requires the property to hold for all generic placements of a graph or for none. Apply it to the property of having an odd number of classes. Our two open sets give one generic witness on each side. The authors fix the metric in Definition 1. Reversing the three axes matches their negative-first convention and preserves algebraic independence.

Counting modulo the determinant-one subgroup instead would double each count. A labelled full-dimensional placement has trivial stabilizer. In particular, the corresponding pairs would be \(18,20\) and \(22,16\), all even. The determinant-one subgroup need not be the identity component. Pooling the two mixed signatures would also obscure the phenomenon, giving 20 and 18.

The planar example of Jackson and Owen \cite{JO} discussed in \cite{GT} concerns oddness in the Minkowski plane. Their preprint \cite[p.~37, note 5]{JO} also mentions an absolute value. Here each signed square itself is prescribed. The change of parity here occurs between two generic placements of a single graph in one fixed space. It answers the general constancy question negatively already in dimension three. We make no assertion for each higher dimension, nor do we decide whether a graph can have both globally rigid and globally flexible generic placements in that space.

\sub{What was already known}Grasegger \cite[Table 10]{G} lists 76 complex realisations with reflections distinct for graph 1034850648000. Martyushev \cite[Sec.~2.1]{M} reports 38 modulo symmetries. The contribution here is the change in parity \emph{within} each real signature. The complex total by itself cannot detect that change.

Dewar, Nixon and Smith \cite[Definition 3.1 and Proposition 3.4]{O} derive the existence of a mixed representative for each generic Euclidean placement from an odd complex realization number greater than one. Their conclusion does not specify the parity in either fixed signature. Here the total complex count is even. 

\sub{A change of real form}The complex isometry in \cite[Remark~4.10]{DG} uses multiplication by the imaginary unit on selected coordinates. Such a change of variables does not identify the two real fibres counted here. Negating the entire form would also negate the data. Both examples above instead have positive squares in both signatures.

\sub{Historical scope}Our test for an earlier counterexample requires two generic starting placements of the same graph in one fixed metric, with finite counts of opposite parity. We found no such pair in the works reviewed. This is a bounded literature search. The known complex count is an input for comparison only.

\sub{Limits of the example}The count changes between two open sets. We do not identify a path connecting them through regular data or classify what happens at their boundaries. No inference about the maximum number of Euclidean realisations is needed.
\newpage
\head{7\quad What Lean verifies}
\sub{From data to placements}Let \(m_i\) be the edge-square map on the 30 unpinned coordinates, with the first \(i\) axes positive. For a placement \(p\), write \(C_i(p)\) for the quotient of \(m_i^{-1}(m_i(p))\) by equality of all pair squares. Competitors range over the entire fibre. The count holds throughout each open set, including at nongeneric placements.

\begin{prop}[Open sets of placements]
For each row below there is an open set \(W\subset\mathbb R^{30}\) containing a preimage of the indicated centre and an algebraically generic placement. Every \(p\in W\) is locally rigid and has the displayed finite cardinality.
\end{prop}
\begin{center}
\begin{tabular}{@{}cccr@{}}\toprule
Centre & Positive index \(i\) & Negative index \(s\) & \(|C_i(p)|\)\\\midrule
\(d_A\)&2&1&9\\
\(d_B\)&2&1&10\\
\(d_A\)&1&2&11\\
\(d_B\)&1&2&8\\\bottomrule
\end{tabular}
\end{center}
\begin{proof}
Take the inverse image of the corresponding open set in Sections 3--5. The positive count at its centre ensures nonemptiness. Each nonzero rational polynomial in the coordinates has a closed zero set with empty interior. There are countably many such polynomials, so Baire's theorem supplies a generic point. For local rigidity at \(p\), map placements continuously to their complete vectors of pair squares. On the fibre there are only finitely many such vectors. A neighbourhood of the vector at \(p\) avoids all the other ones. Its inverse image proves the assertion.
\end{proof}
{\raggedright
\sub{Reading the Lean statement}The comparison target is
\texttt{K46Parity.four\_regions} in \texttt{Challenge.lean}.
Its four conjuncts follow the table in order. The parameter in \texttt{sample}
is the length numerator in units of \(10^{-10}\), before squaring.
The preimage of a centre and the generic witness are separate existences.
Local rigidity means that every sufficiently close equivalent placement is congruent.

\sub{Why two rows suffice}In \texttt{Solution.lean}, the proof is
\texttt{PairOnly.four}. The original sample numbers 2 and 4 become
\texttt{row1} and \texttt{row3} with zero-based indexing.
For each row, \texttt{PairOnly.ready} combines persistence in the 38 boxes
with the local bound from \texttt{G76Local.upperA} or \texttt{G76Local.upperB}.
Then \texttt{PairOnly.classifyOne} determines the counts by inertia.
The lemma \texttt{PairOnly.both} passes to placements and uses each positive
count to obtain a representative at the centre.
The proof needs no certificates for the other seventeen samples.

\sub{Scope}The target formalises the proposition above.
Strict positivity, injectivity and the rank-24 conclusion of Theorem~\ref{parity}
use the separate arguments in Section 5. The comparison does not certify
the history of the search, a perturbation radius or the reading of earlier work.\par}
\newpage
\head{8\quad Reproduction and contributions}
\sub{A short check}From the accompanying directory, run the following with Python 3.12 and assertions enabled. The second command uses NumPy 2.3.5 and SymPy 1.14.0.
\begin{verbatim}
python3 -I -B Controles/rejeu1000000007.py
python3 -I -B Controles/controle65537.py
\end{verbatim}
Both scripts check the two inputs and classify their roots. In the second output the indices are ordered \(3,2,1\), followed by nonreal roots. Both tests give ranks 84 and 172. The supplement checks the six historical profiles independently of the numerical path. It contains arithmetic certificates. The Lean project is a separate archive.

{\raggedright\sub{Formal replay}The V17 project has 118 Lean modules.
Run \texttt{lake build} with Lean 4.37.1 and the pinned dependencies.
The single placeholder in \texttt{Challenge.lean} marks the comparison goal.
The proved target in \texttt{Solution.lean} uses only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
Local Comparator accepted the two exports without its internal sandbox.
Lean, con-ron in verified mode and NanoDa accepted the solution export.
The isolated run was blocked by the host. No registry validation is claimed.\par}

\sub{Contribution statement}Daniel Kanaan directed the investigation, set its priorities and asked for an explicit test of the question of Gortler and Thurston. He requested exact certificates, formal verification and critical review. He did not contribute any part of the mathematical proofs, code or text of this paper.

Under his direction, OpenAI's ChatGPT and Codex developed the mathematical arguments, selected and analysed the examples, searched the literature, wrote and ran the verification code, produced the Lean formalisation, drafted and revised the entire manuscript and prepared the files for possible publication. The internal reviews were also carried out by AI. No independent human verification of this proof is claimed.

\begingroup\small\raggedright
\renewcommand{\refname}{\color{ink}\large References}

\endgroup
\end{document}

%% file: style.tex
\usepackage[margin=25mm,top=23mm,bottom=22mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{143C53}
\definecolor{accent}{HTML}{006955}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,pdfauthor={Daniel Kanaan}]{hyperref}
\newtheoremstyle{focus}{6pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{focus}\newtheorem{thm}{Theorem}\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\head}[1]{\par{\color{ink}\Large\bfseries #1\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\textbf{\color{ink}#1.}\enspace}
\newcommand{\byline}{\smallskip\textbf{Daniel Kanaan}\enspace\href{https://orcid.org/0009-0006-5641-1345}{\small ORCID 0009-0006-5641-1345}\hfill 3 January 2027\par\medskip}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\nominal}{\begin{pmatrix}
18901&22911&22561&39037\\
29242&29450&26206&29347\\
21974&26009&21744&36876\\
32308&28011&32313&25181\\
38854&34538&35400&19039\\
39466&34749&36246&18395
\end{pmatrix}}